\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Independent vertices of small degree in chordless graphs}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}

\newcommand{\file}[1]{\texttt{#1}}

\title[Vertices of small degree in chordless graphs]{Independent vertices of small degree in chordless graphs}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A graph is chordless if no cycle in it has a chord. Elliott, Gould and Hirohata conjectured in 2020 that every
connected chordless graph with $n$ vertices contains at least $n/6$ independent vertices of degree at most $2$. We
show that this is false and find the right number. Every chordless graph with $n\ge4$ vertices, connected or not,
contains at least $(n+10)/8$ independent vertices of degree at most $2$, and for every $n\ge4$ there is a connected
chordless graph that does not contain more than $\lceil(n+10)/8\rceil$ of them. The smallest counterexamples have
$37$ vertices. Up to isomorphism there are nine of them, and two with $38$ vertices. They arise from trees in which
every vertex has degree $1$ or $3$: the leaves are replaced by triangles and the other vertices by copies of
$K_{2,3}$. The proof of the bound is a count over the blocks of the graph and uses a theorem of Plummer on minimally
$2$-connected graphs. One consequence is that, for $t\ge3$, a graph with at least $8t-17$ vertices contains a cycle
with a chord if any $t$ independent vertices have degree sum at least $2t+1$. The number $8t-17$ is best possible.
For $t=3$ and $t=4$ this was proved by Gould, Hirohata and Keller Rorabaugh.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The conjecture}

All graphs in this paper are finite and simple. A \emph{chord} of a cycle is an edge between two vertices of the cycle
that are not neighbors on it. A graph is \emph{chordless} if no cycle in it has a chord. In \cite{EGH} such graphs are
called non-chorded. A $2$-connected graph is chordless if and only if it is minimally $2$-connected, that is, if the
deletion of any edge destroys the $2$-connectedness \cite{Dirac,Plummer}, see \cite[Theorem 2.3]{ARTV}.

For a graph $H$ let $a(H)$ be the largest size of an independent set of vertices that have degree at most $2$ in $H$.
Elliott, Gould and Hirohata \cite[Lemma 2]{EGH} proved that $a(H)\ge n/12$ for every chordless graph $H$ with $n$
vertices. They used this to find vertex-disjoint cycles with chords in graphs in which any $t$ independent vertices have
a large degree sum. For connected graphs they expected a better constant.

\begin{conjecture}[Elliott, Gould and Hirohata {\cite[Conjecture 1]{EGH}}]\label{conj}
Every connected chordless graph $H$ with $n$ vertices satisfies $a(H)\ge n/6$.
\end{conjecture}

They also described two sequences of graphs for which $a(H)/n$ tends to $1/6$, so a larger constant is not possible. The
survey \cite{Gould} of 2022 contains their theorem on cycles \cite[Theorem 12]{Gould} but does not mention the conjecture,
and we have not found any later work on it.

\subsection{A counterexample}\label{sec:example}

Figure~\ref{fig:example} shows a connected graph $H$ with $n=38$ vertices. It consists of four copies of the complete
bipartite graph $K_{2,3}$ and of six triangles, which are joined by nine further edges, drawn thick.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85,b/.style={circle,draw,fill=black,inner sep=1.5pt},w/.style={circle,draw,fill=white,inner sep=1.5pt}]
  \node[b] (m) at (-1.2,1.2) {};
  \node[b] (n) at (1.2,1.2) {};
  \foreach \x in {-5.2,0,5.2} {
    \begin{scope}[shift={(\x,0)}]
      \node[b] (p) at (0,0) {};
      \draw (m)--(p);
      \draw (n)--(p);
      \node[b] (q) at (0,-1) {};
      \draw[ultra thick] (p)--(q);
      \node[b] (c) at (-0.8,-1.7) {};
      \node[b] (d) at (0.8,-1.7) {};
      \draw (c)--(q)--(d);
      \foreach \y in {-1.2,1.2} {
        \begin{scope}[shift={(\y,0)}]
          \node[b] (r) at (0,-2.8) {};
          \draw (c)--(r)--(d);
          \node[b] (s) at (0,-3.8) {};
          \draw[ultra thick] (r)--(s);
          \node[w] (y) at (-0.5,-4.6) {};
          \node[w] (z) at (0.5,-4.6) {};
          \draw (s)--(y)--(z)--(s);
        \end{scope}
      }
    \end{scope}
  }
\end{tikzpicture}
\caption{A counterexample with $38$ vertices. The white vertices have degree $2$, the black ones have degree
$3$.}\label{fig:example}
\end{figure}

The thick edges are bridges, because they join the ten pieces in the form of a tree. So every cycle of $H$ lies in one
of the pieces. A cycle in $K_{2,3}$ has four vertices and no chord, and a triangle has no chord. Hence $H$ is chordless.
The $12$ white vertices have degree $2$, and the $26$ black vertices have degree $3$. The white vertices form six pairs
of adjacent vertices, and there are no other edges between white vertices. So $a(H)=6$, which is less than $38/6$. If we
delete one of the white vertices, then $a(H)$ remains $6$, and we get a counterexample with $37$ vertices.

This graph belongs to a family. Let $T$ be a tree with $k\ge2$ leaves in which every other vertex has degree $3$. Counting
the edges of $T$ shows that there are $k-2$ of these other vertices. Let $G_T$ be the graph that arises from $T$ if every
leaf is replaced by a triangle and every other vertex by a copy of $K_{2,3}$. The edges of $T$ remain, and we call them the
\emph{tree edges} of $G_T$. The tree edge at a leaf is now attached to one vertex of the triangle, and the three tree edges
at another vertex of $T$ are attached to the three vertices of degree $2$ of the copy of $K_{2,3}$. So $G_T$ is a connected
graph with $5(k-2)+3k=8k-10$ vertices. As in the example we see that it is chordless and that $a(G_T)=k$.

Figure~\ref{fig:example} shows such a graph for $k=6$. The graph for $k=3$, with $14$ vertices, is shown in Figure 1 of a
paper of Gould, Hirohata and Keller Rorabaugh \cite{GHK2}. The second sequence of graphs in \cite{EGH} arises from such trees
as well, but there all vertices of the tree are replaced by triangles. This gives $6k-6$ vertices, and again $a(H)=k$. A copy
of $K_{2,3}$ has, like a triangle, three places for the edges of the tree, but two more vertices. By the following theorem one
cannot do better.

\subsection{Results}

\begin{theorem}\label{thm:main}\leavevmode
\begin{enumerate}
\item[(a)] Every chordless graph $H$ with $n\ge4$ vertices, connected or not, satisfies $a(H)\ge(n+10)/8$.
\item[(b)] For every $n\ge4$ there is a connected chordless graph $H$ with $n$ vertices and $a(H)=\lceil(n+10)/8\rceil$.
\end{enumerate}
\end{theorem}

Among the chordless graphs with fewer than four vertices only the complete graphs $K_1$, $K_2$ and $K_3$ violate the bound
in (a). So $a(H)\ge n/8$ holds for all chordless graphs, and $1/8$ is the best possible constant, in place of $1/12$ in
\cite[Lemma 2]{EGH}. Moreover, Conjecture~\ref{conj} is false. The number $\lceil(n+10)/8\rceil$ is smaller than $n/6$ for
$n=37,38,43,44,45,46$ and for all $n\ge49$, and for no other $n$. So the conjecture is false for these $n$ and true for
all others.

The conjecture also fails if $n/6$ is rounded down. The number $\lceil(n+10)/8\rceil$ is smaller than $\lfloor n/6\rfloor$ for $n=54$, for
$60\le n\le62$, for $66\le n\le70$ and for all $n\ge72$, and for no other $n$. So there are infinitely many counterexamples in this form too.

The next result describes the graphs with equality in (a) and those that come next. To \emph{contract} an edge means to
delete it and to identify its ends.

\begin{proposition}\label{prop:extremal}
Let $k\ge3$, and let $H$ be a chordless graph with $a(H)=k$ and with $n$ vertices. Then $n\le8k-10$. Moreover:
\begin{enumerate}
\item[(a)] $n=8k-10$ if and only if $H=G_T$ for a tree $T$ with $k$ leaves in which every other vertex has degree $3$.
\item[(b)] $n=8k-11$ if and only if $H$ arises from such a graph $G_T$ by the deletion of a vertex of degree $2$ or by the
contraction of a tree edge.
\end{enumerate}
\end{proposition}

By Theorem~\ref{thm:main}(a), a graph with $37$ or $38$ vertices is a counterexample to Conjecture~\ref{conj} if and only if
it is connected and chordless with $a(H)=6$. So Proposition~\ref{prop:extremal} with $k=6$ describes all these
counterexamples. There are two with $38$ vertices and nine with $37$ vertices, see the end of Section~\ref{sec:lower}.

Theorem~\ref{thm:main} has a consequence for cycles with chords. For a graph $G$ and $t\ge1$ let $\sigma_t(G)$ be the
smallest sum of the degrees of $t$ independent vertices of $G$, and let $\sigma_t(G)=\infty$ if $G$ does not have $t$
independent vertices.

\begin{corollary}\label{cor:one}
Let $t\ge3$. Every graph $G$ with at least $8t-17$ vertices and $\sigma_t(G)\ge2t+1$ contains a cycle with a chord. The
number $8t-17$ cannot be replaced by $8t-18$.
\end{corollary}

For $t=3$ and $t=4$, where $8t-17$ is $7$ and $15$, this was proved by Gould, Hirohata and Keller Rorabaugh
\cite[Theorem 1.3 and Remark 1]{GHK1}, \cite[Theorem 4 and Remark 2]{GHK2}. Elliott, Gould and Hirohata
\cite[Theorem 5]{EGH} treated all $t$ and any number $k$ of cycles. They proved the following statement with $12t+13$ in
place of $8t-1$.

\begin{corollary}\label{cor:many}
Let $k\ge1$ and $t\ge1$. Every graph $G$ with at least $(10t-1)(k-1)+8t-1$ vertices and $\sigma_t(G)\ge3kt-t+1$ contains
$k$ vertex-disjoint cycles with chords.
\end{corollary}

A bound of a similar kind was found recently by Choi, Gauci, Hlin\v{e}n\'y, Masa\v{r}\'ik and Wesolek
\cite[Lemma 11]{CGHMW} and used for crossing numbers: in a chordless graph with $n$ vertices the numbers
$\max\{3-\deg v,0\}$ add up to at least $n/5$. For blocks there is an old bound. Oxley \cite[Corollary 2.12]{Oxley} proved in 1981
that a minimally $2$-connected graph with $v$ vertices and $e\ge4$ edges has at least $e-v+2$ independent vertices of degree $2$.

We prove Theorem~\ref{thm:main}(b) in Section~\ref{sec:examples}. The bound in (a) follows from an inequality for a single
block in Section~\ref{sec:blocks} and from a formula for $a(H)$ in Section~\ref{sec:formula}. The formula also shows when
equality holds, see Section~\ref{sec:lower}. Section~\ref{sec:cycles} contains the proofs of the corollaries.

\section{Examples for every number of vertices}\label{sec:examples}

We call a vertex of a graph \emph{low} if its degree is at most $2$. So $a(H)$ is the largest number of independent low
vertices of $H$.

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Let $n\ge4$ and $k=\lceil(n+10)/8\rceil$. Then $k\ge2$, and the number $r=8k-10-n$ satisfies $0\le r\le7$. Let $T$ be a tree
with $k$ leaves in which every other vertex has degree $3$. The graph $G_T$ has $8k-10=n+r$ vertices. We make it smaller in
two ways.
\begin{enumerate}
\item[(1)] We delete a vertex of degree $2$ in one of the triangles. What is left of the triangle is an edge. One of its ends
has degree $2$ in the new graph, and the other one has degree $1$.
\item[(2)] We replace one of the copies of $K_{2,3}$ by a single vertex, which becomes an end of all three tree edges.
\end{enumerate}
Step (1) removes one vertex and step (2) removes four. We write $r=4j+l$ with $0\le j\le1$ and $0\le l\le3$, apply (2) $j$
times and apply (1) to $l$ different triangles. This is possible: if $k\ge3$, then $G_T$ has at least one copy of $K_{2,3}$ and
at least three triangles. If $k=2$, then $n\le6$ and $r=6-n\le2$, so $j=0$ and $l\le2$, and $G_T$ has two triangles.

The new graph $H$ is connected and has $n$ vertices. Every cycle still lies in a triangle or in a copy of $K_{2,3}$, so $H$ is
chordless. The vertices in the copies of $K_{2,3}$ and the vertices that come from step (2) have degree $3$. So the low vertices
lie in what is left of the $k$ triangles. There are two of them in each, and they are adjacent, so $a(H)\le k$. In each of the
$k$ places at least one of the two is not the end of a tree edge. We choose one such vertex in each place. These $k$ vertices
are independent, and $a(H)=k$.
\end{proof}

\section{Blocks}\label{sec:blocks}

A \emph{block} of a graph is a maximal connected subgraph that has no cut vertex of its own. A block with at least three
vertices is $2$-connected. The other blocks are the bridges with their ends and the vertices without neighbors. Every
cycle lies in one block, so a graph is chordless if and only if all its blocks are. The structure of the $2$-connected
chordless graphs was found by Dirac \cite{Dirac} and by Plummer \cite{Plummer}. We need the following part of it.

\begin{theorem}[Plummer \cite{Plummer}]\label{thm:plummer}
Let $B$ be a $2$-connected chordless graph that is not a cycle. Then the vertices of degree at least $3$ induce a forest
with at least two components.
\end{theorem}

We quote this from \cite[Theorem 2.9]{ARTV}, where one also finds a proof. Mader \cite{Mader} proved more generally that
in every minimally $k$-connected graph the vertices of degree greater than $k$ induce a forest.

\begin{lemma}\label{lem:count}
Let $B$ be a $2$-connected chordless graph that is not a cycle. Let $N$ be the set of its vertices of degree at least $3$
and $D$ the set of its vertices of degree $2$. Then $|N|\ge2$, and the components of the graph $B[D]$ induced by $D$ are paths,
where a path may consist of a single vertex. The number $c$ of these paths is at least $|N|/2+2$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:plummer} the graph $B[N]$ is a forest with $r\ge2$ components. So $|N|\ge2$, and $B[N]$ has $|N|-r$
edges. A cycle in $B[D]$ would be a component of the connected graph $B$, but $B$ is not a cycle. So the components of
$B[D]$ are paths, and their number is $c=|D|-e$, where $e$ is the number of edges of $B[D]$. We count the edges between $N$
and $D$ in two ways. The degrees of the vertices in $N$ show that there are at least $3|N|-2(|N|-r)=|N|+2r\ge|N|+4$ of them,
and the degrees of the vertices in $D$ show that there are $2|D|-2e=2c$.
\end{proof}

The lemma also follows from a theorem of Oxley \cite[Corollary 2.11]{Oxley} on minimally $2$-connected graphs. It gives at least
$|E(B)|-|V(B)|+2$ vertices of degree $2$ in $B$, no two of them in the same component of $B[D]$, and $|E(B)|-|V(B)|\ge|N|/2$, because
the vertices in $N$ have degree at least $3$.

Later $B$ will be a block of a larger graph $H$, and $X$ will be the set of the cut vertices of $H$ in $B$. They are not low in
$H$, even if they have degree $2$ in $B$.

\begin{lemma}\label{lem:star}
Let $B$ be a $2$-connected chordless graph with $m$ vertices, and let $X$ be a set of $s\ge0$ vertices of $B$. If $B$ is a
cycle, let $s\ge1$. Let $i$ be the largest number of independent vertices that have degree $2$ in $B$ and do not lie in $X$.
Then
\begin{equation}\label{eq:star}\tag{$*$}
  5s+8i\ge m+10 .
\end{equation}
Equality holds only if $B$ is a triangle and $s=1$, or if $B=K_{2,3}$ and $X$ is the set of its vertices of degree $2$. The case
$5s+8i=m+11$ does not occur.
\end{lemma}

\begin{proof}
Let $z=5s+8i-m$. If $B$ is a cycle, then the $m-s$ vertices outside $X$ induce disjoint paths, because $s\ge1$. So
$i\ge(m-s)/2$ and $z\ge3m+s\ge10$. If $z\le11$, then $m=3$ and $s\le2$, hence $i=1$ and $z=5s+5$, which leaves $s=1$ and $z=10$.

Now let $B$ be different from a cycle. We use $N$, $D$ and $c$ as in Lemma~\ref{lem:count}. Let $P_1,\dots,P_c$ be the
components of $B[D]$, let $t_j$ be the number of vertices of $P_j$ and $s_j$ the number of those that lie in $X$, and let $i_j$
be the largest number of independent vertices of $P_j$ outside $X$. With $s_0=|X\cap N|$ we have $m=|N|+\sum_jt_j$,
$s=s_0+\sum_js_j$ and $i=\sum_ji_j$. Therefore
\begin{equation}\label{eq:sum}
  z=5s_0-|N|+\sum_jg_j\qquad\text{with}\qquad g_j=5s_j+8i_j-t_j .
\end{equation}
If $t_j=1$, then $g_j$ is $4$ or $7$, depending on whether the vertex of $P_j$ lies in $X$ or not. If $t_j\ge2$, then the
$t_j-s_j$ vertices of $P_j$ outside $X$ induce disjoint paths, so $i_j\ge(t_j-s_j)/2$ and $g_j\ge3t_j+s_j\ge6$. In all cases
$g_j\ge4$. With $c\ge|N|/2+2$ we get $\sum_jg_j\ge4c\ge2|N|+8$, and $z\ge5s_0+|N|+8\ge10$.

Suppose that $z\le11$. Then $s_0=0$ and $|N|\le3$. By \eqref{eq:sum} we have $4c\le\sum_jg_j=z+|N|\le14$, so $c\le3$. Since
$c\ge|N|/2+2$ and $|N|\ge2$, we get $|N|=2$ and $c=3$, and now $g_1+g_2+g_3\le13$. This is possible only if all three numbers
are $4$, because every other value is at least $6$. Then $z=10$, and $D$ consists of three vertices, which all lie in $X$. No
two of them are adjacent, and by Theorem~\ref{thm:plummer} the two vertices in $N$ are not adjacent either. So $B=K_{2,3}$ and
$X=D$.
\end{proof}

\section{A formula for \texorpdfstring{$a(H)$}{a(H)}}\label{sec:formula}

Let $H$ be a connected graph with $n\ge2$ vertices. Let $b$ be the number of its $2$-connected blocks and $q$ the number of
its bridges. For a vertex $x$ let $b(x)$ be the number of $2$-connected blocks that contain $x$, and let $q(x)$ be the number of
bridges that end in $x$. Let $W$ be the set of the vertices $x$ with $b(x)=0$, and let $C$ be the set of the vertices $x$ with
$b(x)\ge1$ and $b(x)+q(x)\ge2$. So $C$ consists of the cut vertices of $H$ that lie in $2$-connected blocks. For a
$2$-connected block $B$ let $m_B$ be the number of its vertices, let $s_B$ be the number of its vertices in $C$, and let $i_B$
be the largest number of independent vertices that have degree $2$ in $B$ and do not lie in $C$. Let $a_W$ be the largest
number of independent vertices $x\in W$ with $q(x)\le2$.

\begin{lemma}\label{lem:formula}
With this notation every connected graph $H$ with $n\ge2$ vertices satisfies
\begin{equation}\label{eq:formula}
\begin{aligned}
  8\,a(H)=n+10&+\sum_B\bigl(5s_B+8i_B-m_B-10\bigr)+\sum_{x\in C}\bigl(6(b(x)-1)+5(q(x)-1)\bigr)\\
  &+8a_W+\sum_{x\in W}\bigl(5q(x)-11\bigr),
\end{aligned}
\end{equation}
where $B$ runs through the $2$-connected blocks of $H$.
\end{lemma}

\begin{proof}
A vertex $x\in W$ is low if and only if $q(x)\le2$. A vertex outside $W$ is low if and only if it does not lie in $C$ and has
degree $2$ in the only block that contains it. All its neighbors lie in this block. So no edge joins two low vertices in
different $2$-connected blocks, or a low vertex in $W$ and a low vertex outside $W$. Hence
\begin{equation}\label{eq:low}
  a(H)=a_W+\sum_Bi_B .
\end{equation}
Next we count the vertices. We can build up $H$ from its blocks, one after the other, such that each new block has exactly one
vertex in common with the part that is already there. So $n-1=q+\sum_B(m_B-1)$. A vertex outside $W\cup C$ lies in exactly one
$2$-connected block and on no bridge. With $\beta=\sum_{x\in C}b(x)$ we get
\[
  \sum_Bs_B=\beta,\qquad\sum_Bm_B=n-|W|-|C|+\beta,\qquad\sum_{x\in W\cup C}q(x)=2q .
\]
The second equation and the count of the vertices give $\beta=|W|+|C|+b-q-1$. If we leave out the terms with $i_B$ and $a_W$,
then the right side of \eqref{eq:formula} is
\begin{multline*}
  n+10+5\beta-(n-|W|-|C|+\beta)-10b+6\beta-11|C|+10q-11|W|\\
  =10\bigl(1+\beta-|W|-|C|-b+q\bigr)=0 .
\end{multline*}
The terms with $i_B$ and $a_W$ add up to $8\,a(H)$ by \eqref{eq:low}.
\end{proof}

\section{The lower bound and the extremal graphs}\label{sec:lower}

\begin{lemma}\label{lem:terms}
Let $H$ be a connected chordless graph with $n\ge4$ vertices that is not a cycle. Then $8\,a(H)\ge n+10$. If $8\,a(H)=n+10$, then
$H$ is one of the graphs $G_T$. If $8\,a(H)=n+11$, then $H$ arises from a graph $G_T$ by the deletion of a vertex of degree $2$ or
by the contraction of a tree edge.
\end{lemma}

\begin{proof}
We go through the right side of \eqref{eq:formula}.

\smallskip
\emph{The blocks.} If a block $B$ is a cycle, then it contains a vertex of $C$, because $H$ is connected and is not a cycle. So
we can apply Lemma~\ref{lem:star} to all $2$-connected blocks, where $X$ is the set of the vertices of $B$ in $C$. By
\eqref{eq:star} the number $5s_B+8i_B-m_B-10$ is never negative. It is never $1$, and it is $0$ only if $B$ is a triangle with
one vertex in $C$, or if $B=K_{2,3}$ and its vertices of degree $2$ are its vertices in $C$.

\smallskip
\emph{The vertices in $C$.} If $q(x)\ge1$, then $6(b(x)-1)+5(q(x)-1)$ is $0$ for $b(x)=q(x)=1$ and at least $5$ otherwise. If
$q(x)=0$, then $b(x)\ge2$, and the number is $1$ for $b(x)=2$ and at least $7$ otherwise.

\smallskip
\emph{The vertices in $W$.} All edges at these vertices are bridges, so $q(x)$ is the degree of $x\in W$. If $q(x)\ge3$, then
$5q(x)-11\ge4$. The low vertices in $W$ induce a graph without cycles in which all degrees are at most $2$, that is, disjoint
paths. Let $P$ be one of these paths and $t$ the number of its vertices. It contributes $\lceil t/2\rceil$ to $a_W$, and
$5q(x)-11$ is $-1$ for a vertex of degree $2$ and $-6$ for a vertex of degree $1$. If $P$ does not contain a vertex of degree
$1$, then the contribution of $P$ to the second line of \eqref{eq:formula} is $8\lceil t/2\rceil-t\ge3t\ge3$. If $P$ contains one
such vertex, then it is $8\lceil t/2\rceil-t-5$. This is $2$ for $t=1$, it is $1$ for $t=2$, and it is at least $3t-5\ge4$ for
$t\ge3$. If $P$ contains two such vertices, then they are its ends and no other edge of $H$ meets $P$. So $H=P$, and the
contribution is $8\lceil n/2\rceil-n-10\ge3n-10\ge2$.

\smallskip
So all contributions are nonnegative, and $8\,a(H)\ge n+10$.

Let $8\,a(H)=n+10$. Then all contributions are $0$. So $W$ is empty, every vertex in $C$ lies in exactly one $2$-connected block
and on exactly one bridge, and the $2$-connected blocks are triangles with one vertex in $C$ and copies of $K_{2,3}$ whose
vertices of degree $2$ are their vertices in $C$. If we contract all edges that are not bridges, we get a tree $T$. The triangles
become its leaves and the copies of $K_{2,3}$ become vertices of degree $3$. So $H=G_T$.

Let $8\,a(H)=n+11$. Then one contribution is $1$ and all others are $0$. There are two possibilities. The first one is that there
is a vertex $x\in C$ with $b(x)=2$ and $q(x)=0$. We replace $x$ by two adjacent vertices, one for each of the two blocks that
contain $x$. The new edge is a bridge. This gives a connected chordless graph for which all contributions are $0$, and as we have
just seen it is a graph $G_T$. We get $H$ back by the contraction of a tree edge. The second possibility is that $W$ consists of
two adjacent vertices, one of degree $1$ and one of degree $2$. We add a vertex that is adjacent to both. Again all contributions
are $0$ for the new graph, so it is a graph $G_T$, and we get $H$ back by the deletion of a vertex of degree $2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
If $H$ is a cycle, then $a(H)=\lfloor n/2\rfloor$. For $n=4$ we have $8\,a(H)=16>n+10$, and for $n\ge5$ we have
$8\,a(H)\ge4(n-1)\ge n+10$. For all other connected graphs $H$ we use Lemma~\ref{lem:terms}. Now let $H$ have $r\ge2$ components.
Every connected chordless graph $K$ with $n'$ vertices satisfies $8\,a(K)\ge n'+5$. For $n'\ge4$ we have just seen this, and for
$n'\le3$ it is clear, since $a(K)\ge1$. We add these inequalities for the components of $H$ and get
$8\,a(H)\ge n+5r\ge n+10$.
\end{proof}

The argument for $r\ge2$ components does not use that $n\ge4$. So the bound holds also for the graphs with fewer than four
vertices that are not connected. The connected ones are $K_1$, $K_2$, $K_3$ and the path with three vertices, for which $a=2$.

\begin{proof}[Proof of Proposition~\ref{prop:extremal}]
By Theorem~\ref{thm:main}(a) we have $n\le8k-10$. We have seen that $a(G_T)=k$, and in Section~\ref{sec:examples} that the
deletion of a vertex of degree $2$ does not change this. If we contract a tree edge of $G_T$, we get a vertex of degree $4$, and
all other degrees remain the same. The low vertices and the edges between them do not change, and every cycle still lies in a
triangle or in a copy of $K_{2,3}$. So the new graph is chordless, and its value of $a$ is again $k$.

Conversely, let $H$ be a chordless graph with $a(H)=k\ge3$ and $n=8k-10$ or $n=8k-11$. This means that $8\,a(H)$ is $n+10$ or
$n+11$, and $n\ge13$. If $H$ had $r\ge3$ components, we would get $8\,a(H)\ge n+5r\ge n+15$. If $H$ had two components, one of them
would have at least four vertices, and we would get $8\,a(H)\ge n+10+5$. So $H$ is connected. It is not a cycle, because
$4(n-1)>n+11$. So Lemma~\ref{lem:terms} proves the claim.
\end{proof}

Now we count the graphs for $k=6$. There are two trees $T$ with six leaves and four vertices of degree $3$, because the four
vertices can form a path or a star. So there are two extremal graphs with $38$ vertices. The one for the star is shown in
Figure~\ref{fig:example}. A graph in (b) has exactly one vertex of degree $1$ or $4$, and this vertex shows at which leaf or at
which edge of $T$ the change was made. Two leaves or two edges of $T$ give isomorphic graphs if and only if an automorphism of
$T$ maps one to the other. The first tree has two kinds of leaves and four kinds of edges in this sense, and the second one has
one kind of leaves and two kinds of edges. So there are $2+4+1+2=9$ graphs with $37$ vertices.

\section{Degree sums and cycles with chords}\label{sec:cycles}

\begin{proof}[Proof of Corollary~\ref{cor:one}]
Let $G$ be a chordless graph with $n\ge8t-17$ vertices. Then $n\ge7$, and Theorem~\ref{thm:main} gives
$a(G)\ge(n+10)/8\ge(8t-7)/8>t-1$. So $G$ has $t$ independent vertices of degree at most $2$, and $\sigma_t(G)\le2t$. This proves
the first statement.

For the second one let $T$ be a tree with $t-1\ge2$ leaves in which every other vertex has degree $3$. The graph $G_T$ is
chordless, it has $8(t-1)-10=8t-18$ vertices, and $a(G_T)=t-1$. All its vertices have degree $2$ or $3$. So among $t$
independent vertices at least one has degree $3$, and the sum of their degrees is at least $2t+1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:many}]
A chordless graph $H$ with at least $8t-1$ vertices satisfies $a(H)\ge(8t+9)/8>t+1$ by Theorem~\ref{thm:main}, so
\begin{equation}\label{eq:twomore}
  \text{$H$ contains $t+2$ independent vertices of degree at most $2$.}
\end{equation}
For $k=1$ this proves the claim, because then $\sigma_t(H)\le2t$. For $k\ge2$ we follow the proof of \cite[Theorem 5]{EGH}. We
only have to check what happens if the number $12t+13$ is replaced by $8t-1$. This number is used there in the following places.

For $t\le4$ the statement is reduced to earlier theorems \cite[Theorems 1 to 4]{EGH}, which need $4k$, $4k$, $8k+5$ and $11k+7$
vertices for $t=1,2,3,4$. The number $(10t-1)(k-1)+8t-1$ is larger than this in each case.

For $t\ge5$ the authors consider a counterexample $G$. They choose $k-1$ vertex-disjoint cycles with chords in $G$ that have
as few vertices as possible and satisfy two further conditions. The graph $H$ induced by the remaining vertices is chordless.
They show in Claim 1 that $H$ has at least $12t+13$ vertices. For this they assume that $H$ has at most $12t+12$ vertices and
conclude that each of the $k-1$ cycles has at most $10t-1$ vertices. The conclusion remains true if we assume that $H$ has at
most $8t-2$ vertices, because $8t-2\le12t+12$. So all $k-1$ cycles together have at most $(10t-1)(k-1)$ vertices, and at least
$8t-1$ vertices are left for $H$, a contradiction. Hence $H$ has at least $8t-1$ vertices.

After that the number is used only once more, in order to find $t+2$ independent vertices of degree at most $2$ in $H$ with
\cite[Lemma 2]{EGH}. Now \eqref{eq:twomore} gives these vertices. The rest of the proof remains as it is.
\end{proof}

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, share no code, and
run for less than a minute each. No computation is used in the proofs.

The program \file{verify.py} works with the definitions: it lists all cycles and looks for chords, and it finds $a(H)$ by
trying all possibilities. In this way it checks the eleven counterexamples with $37$ and $38$ vertices, which are listed in the
file \file{examples.json}, the graphs of Section~\ref{sec:examples} for $n\le60$, and Theorem~\ref{thm:main}(a) for all chordless
graphs with at most $9$ vertices and all connected ones with $10$ vertices. For the connected ones it also checks the formula of
Lemma~\ref{lem:formula}.

The program \file{second\_check.py} puts graphs together from their blocks. Up to isomorphism there are $121$ chordless graphs
with at most $10$ vertices that are $2$-connected. For all of them it checks Theorem~\ref{thm:plummer}, Lemma~\ref{lem:count},
and Lemma~\ref{lem:star} with all sets $X$. For $4\le n\le60$ it confirms that $\lceil(n+10)/8\rceil$ is the smallest value of $a(H)$
among the connected chordless graphs with $n$ vertices whose blocks have at most $10$ vertices. It also makes a complete list of
the connected chordless graphs with $a(H)=3$. For $n=7,\dots,14$ there are $25$, $25$, $22$, $17$, $11$, $6$, $2$ and $1$ of them,
and there are none with more vertices. With the argument $4$ it does the same for $a(H)=4$ and finds three graphs with $21$
vertices, one with $22$ and none with more. For $k=6$ it builds the graphs of Proposition~\ref{prop:extremal} and finds two and
nine of them, the same numbers as our count by hand.

\section{Open questions}\label{sec:open}

For $k\ge2$ we do not know how many vertices are needed in Corollary~\ref{cor:many}. Let $t\ge2$. The disjoint union of a
complete graph with $4k-1$ vertices and $t-2$ triangles has $4k+3t-7$ vertices. It does not contain $k$ vertex-disjoint cycles
with chords, and it does not have $t$ independent vertices, so $\sigma_t=\infty$. Hence at least $4k+3t-6$ vertices are needed. For
$t=2$ this is the right number, by a theorem of Chiba, Fujita, Gao and Li \cite{CFGL}. For $k=1$ and $t\ge4$ it is not, by
Corollary~\ref{cor:one}.

One can ask the question of this paper also for the graphs in which no cycle has more than one chord. They, too, contain
vertices of degree at most $2$, because every graph with minimum degree at least $3$ contains a cycle with at least two chords,
see \cite[Theorem 15]{Gould}. How many independent vertices of degree at most $2$ does such a graph with $n$ vertices contain at
least?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}